\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.84in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{A Wolstenholme-prime obstruction to a colored partition valuation conjecture}
\author{Sarvesh Kapre}
\date{December 12, 2026}
\hypersetup{pdftitle={A Wolstenholme-prime obstruction to a colored partition valuation conjecture},pdfauthor={Sarvesh Kapre}}
\begin{document}
\maketitle
\noindent\textbf{Abstract.} A binomial coefficient controls the leading residue in a dilation congruence. The Wolstenholme prime $16843$ yields a counterexample to Conjecture 6.2 of Ulas and \.{Z}mija at the first positive index.
\medskip

Let \(p\ge5\) be prime. Write
\[
 D(x)=\frac1{1-x}\prod_{i\ge0}(1-x^{p^i})^{-(p-1)}
      =\sum_{n\ge0}d_1(n)x^n
\]
for the color-one parameter in Ulas and \.{Z}mija's notation \cite{uz}.
Their Conjecture 6.2 predicts
\(\nu_p(d_1(p^2n)-d_1(n))=3+\nu_p(n)\).
We compute its leading residue in terms of a Wolstenholme binomial
coefficient and disprove the equality at \(p=16843\), \(n=1\).

\begin{theorem}
For every prime \(p\ge5\) and every \(n\ge0\),
\[
 d_1(p^2 n)-d_1(n)
 \equiv n\left(\binom{2p-1}{p-1}-1\right)\pmod{p^4}.
\]
In particular for \(p\nmid n\) the claimed valuation is exactly
three if and only if \(p\) is not a Wolstenholme prime. For
\(p=16843\) the difference is divisible by \(p^4\) for every \(n\).
\end{theorem}

\section{Extraction at multiples of the base}

Let \(\Lambda_p\) retain the coefficients at multiples of \(p\)
and rescale their indices by \(p\). Define
\[
 h(x)=(1-x^p)(1-x)^{-p}.
\]
The functional equation \(D(x)=D(x^p)h(x)\) follows directly from the
product. Thus \(\Lambda_p D=D\Lambda_p h\). The binomial theorem
gives \(h\equiv1\pmod p\), and iteration of the functional equation
gives \(D\equiv1\pmod p\). For \(r\ge0\) put
\[
 U(r)=\binom{pr+p-1}{p-1}
     =\prod_{a=1}^{p-1}\left(1+\frac{pr}{a}\right).
\]
The constant coefficient of \(\Lambda_p h\) is one, and its
coefficient at \(x^r\), \(r\ge1\), is \(U(r)-U(r-1)\).

\section{The first nonzero residue}

Work with rational numbers of denominator prime to \(p\), and
write \(H_j=\sum_{a=1}^{p-1}a^{-j}\). For \(j=1,2,3\), the sum is
zero modulo \(p\) since \(1\le j<p-1\). Also
\[
 2H_1\equiv-pH_2-p^2H_3\equiv-pH_2\pmod{p^3}.
\]
Indeed, substitute \(p-a\) for \(a\) and expand
\((p-a)^{-1}\) through terms of degree two in \(p\).
In particular \(H_1\equiv0\pmod{p^2}\).
The elementary symmetric polynomials in \(a^{-1}\) have the first
three values
\[
 H_1,\qquad \frac{H_1^2-H_2}{2},\qquad
 \frac{H_1^3-3H_1H_2+2H_3}{6}.
\]
The last is zero modulo \(p\), so product expansion yields
\[
 U(r)\equiv1+prH_1-\frac{p^2r^2}{2}H_2
       \equiv1-\frac{p^2H_2}{2}r(r+1)\pmod{p^4}.
\]
In particular, if \(E=U(1)-1\), then \(p^3\mid E\) and
\[
 U(r)-U(r-1)\equiv rE\pmod{p^4}.
\]
Consequently
\[
 \Lambda_p D-D
 =D(\Lambda_p h-1)
 \equiv E\sum_{r\ge1}r x^r\pmod{p^4},
\]
where we used \(D\equiv1\pmod p\). The resulting congruence
\(d_1(pn)-d_1(n)\equiv nE\pmod{p^4}\), applied at \(n\) and
\(pn\), gives the theorem since \(pE\equiv0\pmod{p^4}\).

\section{An integer certificate for 16843}

This value of \(p\) is classical \cite{mcintosh}. A direct calculation
of a truncated product verifies the relevant congruence without using
a Bernoulli-number table. Put \(M=p^4=80478114820849201\) and form
\[
 P(z)=\prod_{a=1}^{p-1}(a+z)\pmod{(M,z^4)}.
\]
The four coefficients in ascending order are
\[
 (57610133467800119,\ 32300187388763320,\ %
  25421591820596480,\ 31655843094410044).
\]
They can be reproduced starting from \((1,0,0,0)\) and replacing
\((b_0,b_1,b_2,b_3)\) by
\((ab_0,b_0+ab_1,b_1+ab_2,b_2+ab_3)\) modulo \(M\) at each step.
Multiplying the last three entries by \(p,p^2,p^3\), respectively,
gives zero modulo \(M\). Hence \(P(pr)\equiv P(0)\pmod M\).
The constant term is \((p-1)!\), which is coprime to \(M\), so
\(U(r)\equiv1\pmod M\) for all \(r\).
For \(n=1\), this gives a valuation of at least four where the
conjecture predicts three. The color parameter is one, so the
witness is also outside the separately stated class
\(m\equiv p-1\pmod p\).

\paragraph{Verification.} Lean verifies the counterexample at $16843$ using a modular certificate. The general leading residue is a written argument.

\par\medskip\noindent{\small\textbf{Proof files and authorship.}
\href{https://github.com/sarveshkapre/discoveries/tree/455bd8e7ad35d92e4be0a9a040e54573e6d30ee2/solves/colored-partitions-62}{Lean source at the proof revision}. Sarvesh Kapre directed the research and reviewed the full mathematical argument. OpenAI Codex developed the arguments, wrote the Lean proofs and drafted the manuscript. The text is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}

\end{document}